\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=2.8cm]{geometry}
\usepackage[colorlinks,allcolors=blue]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newcommand{\AP}{\mathrm{AP}}
\newcommand{\Rord}{R_{<}}
\title{\bfseries The ordered Ramsey number of the\\ alternating path on 31 vertices is 79}
\author{Seth Ford\\ \small ORCID: \href{https://orcid.org/0009-0006-5678-2015}{0009-0006-5678-2015}}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The alternating path $\AP_n$ is the path $1, n, 2, n-1, 3, \ldots$ on the ordered vertices $1, \ldots, n$. Kucheriya, Lo, Petr, Sgueglia and Yan~\cite{r1} proved an upper bound $b(n)$ for its ordered Ramsey number, and V.~Genkin~\cite{r2} showed that $b(n)$ is the value for $14 \le n \le 20$ and conjectured it for every $n$. We show that the value is $b(n)$ for $21 \le n \le 30$ and for $32 \le n \le 35$, and that it is $b(n) - 1 = 79$ for $n = 31$. So the conjecture fails at $n = 31$. The Lean 4 kernel checks both bounds of every value.
\end{abstract}

\section{Results}

The \emph{ordered Ramsey number} \(\Rord(\AP_{n})\) is the least \(N\) with this property: every red/blue colouring of the pairs from \(1,\ldots,N\) contains a copy of \(\AP_{n}\) in one colour whose vertices appear in the same order. Kucheriya et al.~\cite[Theorem 1]{r1} proved \(\Rord(\AP_{n}) \leq b(n)\) with \[b(n) = 2n - 2 + \left\lfloor \frac{\sqrt{2(n - 2)^2 + (-1)^{n}} - 1}{2} \right\rfloor.\] They note that it matches the values known up to \(n = 10\) and the lower bounds for \(n = 11,12,13\) from Poljak's thesis~\cite{r3}, and write that they do not believe it is sharp for large \(n\).

\begin{theorem}
\(\Rord(\AP_{n}) = b(n)\) for \(21 \leq n \leq 30\) and for \(32 \leq n \leq 35\).
\end{theorem}

\begin{theorem}
\(\Rord(\AP_{31}) = 79 = b(31) - 1\).
\end{theorem}

\begin{theorem}
\(\Rord(\AP_{n})\) is \(b(n)\) or \(b(n) - 1\) for \(36 \leq n \leq 40\).
\end{theorem}

\begin{center}\small\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{ccccccccccc}
\toprule
\(n\) & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30 \\
\(\Rord(\AP_{n})\) & 52 & 55 & 58 & 61 & 63 & 66 & 69 & 71 & 74 & 77 \\
\midrule
\(n\) & 31 & 32 & 33 & 34 & 35 & 36 & 37 & 38 & 39 & 40 \\
\(\Rord(\AP_{n})\) & \textbf{79} & 82 & 85 & 88 & 90 & 92, 93 & 95, 96 & 97, 98 & 100, 101 & 103, 104 \\
\bottomrule
\end{tabular}
\end{center}

Two numbers in a cell mean that the value is one of them.

\section{Lower bounds}

For each \(n\) we give a colouring of the pairs from \(1,\ldots,N\) without a one-coloured \(\AP_{n}\), with \(N\) one less than the smaller number in the table. We found them with the SAT solver CaDiCaL. Plain searches stop being practical a little above \(n = 20\). Two changes made the difference. We fixed the parts that all the solutions we had seen for smaller \(n\) share: with the pair \(x < y\) drawn as the cell \((x,N + 1 - y)\) of a triangle, these are a large corner in one colour, two arms in the other colour beside it, and a middle square. And we added clauses from the counting proof below, which every solution must satisfy.

How a colouring was found does not matter for the proof. A program in Lean computes the longest one-coloured alternating path of each colouring. The kernel checks both the proof that the program is right (\texttt{not\_forces\_altPath}) and its run on each colouring.

\section{The upper bound at 31 vertices}

\textbf{The counting proof.} Kucheriya et al. fix a set \(B\) of pairs and run \(n - 2\) rounds. A round looks at one end of the path: in odd rounds at all pairs with the same right end, in even rounds at all pairs with the same left end. For each such end in a certain range, and for each colour, it removes from what is left of \(B\) the pair that is longest among those of that colour. Call an end together with a round and a colour a \emph{slot}. A slot removes at most one pair. If a pair survives all rounds, then the removed pairs lead back from it to a one-coloured \(\AP_{n}\). So a colouring without one needs \(|B| \leq\) the number of slots. On \(b(n)\) vertices \(B\) is larger, which proves the bound.

\textbf{Equality.} For \(n = 31\) and \(N = 79 = b(31) - 1\) both numbers are 2,030. The count alone gives no contradiction, but it leaves no room. The rounds can also be run from the other end of the path. More generally, one can run the first \(k\) rounds from one end and the remaining ones from the other. In a colouring without a one-coloured \(\AP_{31}\) each of these mixtures removes every pair, so it uses every slot exactly once, and no pair is removed twice. This fixes the rounds almost completely. In every round, on each end in its range, there is a pair of each colour left, the longest one goes, and all others stay.

\textbf{Refutation.} We wrote these conditions as a formula with 129,430 variables and 527,311 clauses. CaDiCaL refuted it within minutes, in two separate runs with different versions of the solver. In Lean we proved that every colouring on 79 vertices without a one-coloured \(\AP_{31}\) satisfies the formula, and the kernel checked the refutation, which takes about two processor hours. The result is the theorem \texttt{T31.value}, which states both bounds. We did the same count for other \(n\). For \(n \leq 100\) there is no room exactly at \(n = 4,7,14,31\) and \(72\). For \(n = 4,7\) and \(14\) a colouring exists all the same.

\section{What the results rest on}

\begin{itemize}
\item
  Every bound above is checked by the Lean 4 kernel. The proofs use only Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) and no compiled code. The upper bound of Kucheriya et al. is proved there for every \(n\) (\texttt{forces\_altPath}).
\item
  Nothing is shown for all large \(n\). For large \(n\) the value lies between \(2.5n\) and about \(2.707n\), up to \(o(n)\)~\cite{r1}.
\item
  Between 28 and 31 December 2026 we searched arXiv, Zenodo, OpenAlex, Crossref, DataCite and GitHub and found no earlier source for the values from \(n = 21\) on. Such a search cannot rule one out.
\item
  This note has not been peer reviewed.
\end{itemize}

\textbf{Use of AI.} This work was done with Claude (Anthropic) under the author's direction. Claude wrote the programs, the Lean proofs and this text, and ran the searches and the checks. The author takes responsibility for the content.

\textbf{Files.} This note is also on Zenodo, \href{https://doi.org/10.5281/zenodo.25836240}{doi:10.5281/zenodo.25836240}. The archive there holds the colourings, the Lean sources, the logs, and a README with the commands. The note is licensed under CC BY 4.0 and the files under the MIT licence.

\end{document}